\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\ifdefined\pdfglyphtounicode
  \pdfglyphtounicode{parenleftbig}{0028}
  \pdfglyphtounicode{parenrightbig}{0029}
  \pdfglyphtounicode{bracketleftbig}{005B}
  \pdfglyphtounicode{bracketrightbig}{005D}
  \pdfglyphtounicode{parenleftBig}{0028}
  \pdfglyphtounicode{parenrightBig}{0029}
  \pdfglyphtounicode{bracketleftBig}{005B}
  \pdfglyphtounicode{bracketrightBig}{005D}
  \pdfglyphtounicode{nequal}{2260}
\fi
\usepackage{xcolor}
\usepackage{booktabs,enumitem,microtype,needspace}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{Relative implication for point spectra}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={Relative Implication for Point Spectra over the Rational Numbers},
  pdfkeywords={rational points, existential theory, function fields, genus-one curves, ultraproducts}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{remark}

\newtheorem{example}[theorem]{Example}
\newcommand{\FF}{\mathbb F}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\ZZ}{\mathbb Z}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\GL}{GL}
\newcommand{\CC}{\mathbb C}
\newcommand{\RR}{\mathbb R}
\newcommand{\PP}{\mathcal P}
\newcommand{\ResImp}{\mathcal R}
\newcommand{\GalQ}{G_{\QQ}}
\newcommand{\prm}{\mathrm{pr}}
\newcommand{\alg}{\overline{\QQ}}
\newcommand{\etale}{\'etale}
\setlist{itemsep=2pt,topsep=4pt}

\allowdisplaybreaks[2]
\begin{document}
\title{Relative Implication for Point Spectra\\over the Rational Numbers}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle
\vspace{-1.4em}

\begin{abstract}
We exhibit a genus-one curve $C$ and a surface $Y$ over $\QQ$,
both smooth, projective and geometrically integral, such that no
first-order sentence about $F$ detects whether $Y(F(C))$ is
nonempty, even among formally real fields. The same obstruction is
realized by one equation in six unknowns over $F(Z)$ with $Z$
named. On number fields the condition is uniformly first-order
by Rumely's coding theorem, but no existential sentence suffices.
For two smooth projective geometrically integral curves, a smooth
projective point test always exists.
Neither finite type nor proper point spectra form a Heyting algebra.
We give explicit arithmetic witnesses. Over a field of degree
$212264$ exactly two fibres occur as images of maps from $C$ to $Y$.
The map degrees are precisely $105481$ times the odd squares.
\end{abstract}
\noindent\textbf{Keywords:} rational points, existential theories, isogenies, ultraproducts, Heyting algebras.

\noindent\textbf{2020 Mathematics Subject Classification:} 14G05, 03C20, 11G05, 14H52.

\section{A point condition on the ground field}

Write $\PP(X)=\{F/\QQ:X(F)\ne\varnothing\}$ for the \emph{point
spectrum} of a finite type $\QQ$-scheme. We allow all extension
fields. Such a class is preserved by field embeddings, as in the
language of detection functors \cite[\S4]{Merkurjev}. Consider
\begin{equation}\label{e:R}
 \ResImp(X,Y)=\{F/\QQ:\ \text{for every }L/F,\
                   X(L)\ne\varnothing\ \Longrightarrow\ Y(L)\ne\varnothing\}.
\end{equation}
A single implication evaluated at $F$ is always first-order.
The quantifier over extensions in \eqref{e:R} changes the problem.

\begin{theorem}\label{t:main}
There are a genus-one curve $C$ and a surface $Y$ over $\QQ$,
both smooth, projective and geometrically integral, for which
$R=\ResImp(C,Y)$ has the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $R$ is an increasing union of point spectra of smooth
projective schemes. Even among formally real fields it is not
axiomatizable by a set of first-order sentences.
\item On number fields $R$ has a uniform first-order definition.
No existential or universal sentence defines it even on number
fields admitting a real embedding.
\item In each of the lattices of finite type and of proper point
spectra there is no greatest $D$ satisfying
$D\cap\PP(C)\subseteq\PP(Y)$.
\end{enumerate}
For two smooth projective geometrically integral curves in place
of $C,Y$, the relative implication is always the point spectrum
of a smooth projective scheme.
\end{theorem}

\smallskip
We use the language of rings with rational constants. A named
indeterminate in a function field is always specified explicitly.
In (ii) only the base field is restricted. Extensions $L$ in
\eqref{e:R} are still arbitrary. The positive assertion for
number fields is a direct application of Rumely \cite{Rumely}.
The negative assertions use two different arguments, one by
ultraproducts and the other by Hilbert irreducibility.

For a smooth projective geometrically integral curve $C$ and a
projective $Y$, the condition is equivalent to
$Y(F(C))\ne\varnothing$. Anscombe and Fehm
\cite[Proposition~5.1]{AFuniv} proved that inclusion of existential
theories of the ground fields passes to the function fields of a
fixed geometrically integral variety, even with constants from
the original function field. Thus the full existential theory
of $F$ determines the answer. Can one test a \emph{single}
existential sentence about $F(C)$ by a single sentence about $F$?
This asks for an interpretation of sentences in the
sense of \cite[Definition~2.7]{AFinterp}. Section~\ref{sec:poly}
gives the obstruction even for a single polynomial equation
over the rational function field with a named indeterminate.
Denef \cite{Denef} studies undecidability as the input equation
varies over a fixed rational function field. Here we keep the
equation fixed and vary the ground field.

The arithmetic result describes how membership in $R$ can require
maps of unbounded degree. For a nonconstant morphism $f$ from
$C_F$ put $\delta(f)=[F(C):F(f(C))]$, with the reduced image.
The surface admits a morphism $\pi:Y\to S$ to the genus-two
curve in \eqref{e:S}.

\begin{theorem}\label{t:arith}
Let $a,b>1$ be coprime squarefree integers with all prime factors
congruent to $1$ modulo $24$. Suppose that
\[
                     9/10\le a/b\le10/9 .
\]
Write $n=ab$ and let $r_0$ be its least prime factor. There is
a number field $F_n\subset\RR$ such that
\[
  [F_n:\QQ]=2\prod_{r\mid n}(r+1),\qquad
  \{\delta(f):f:C_{F_n}\to Y_{F_n}\}
         =\{n m^2:m\ge1\text{ odd}\}.
\]
Here and below products indexed by $r\mid n$ are over primes.
Every morphism is nonconstant. Precisely two smooth fibres occur
as images. Each gives all the displayed degrees, and every map to
it is an odd multiple of the cyclic quotient, up to translation
as in Proposition~\ref{p:maps}. No proper subfield of $F_n$ belongs
to $R$. The field $F_n$ is linearly disjoint from every number
field of degree less than $r_0$.
\end{theorem}

In particular $a=313$ and $b=337$ give
$[F_n:\QQ]=2\cdot314\cdot338=212264$ and minimum degree
$313\cdot337=105481$. The notation $F_n$ suppresses the ordered
factorization. The construction specifies the field by a tuple of
cyclic subgroups and a square root in \eqref{e:F}.
Taking consecutive primes $p,q$ in the progression $1\bmod 24$
gives infinitely many examples, since $p/q\to1$ by the prime number
theorem in arithmetic progressions \cite{Davenport}. The least degree
$pq$ is then asymptotically half the field degree.

\subsection*{The construction}
We vary the quotient of one marked elliptic curve. At the chosen
real embedding the two groups of primes change the period ratio
by the factor $a/b$. Changing just one kernel direction changes
this factor by the square of a prime or its reciprocal. The resulting
signs on a double cover restrict the subfields of its quadratic
extension. At $7$ the same cover has a local obstruction, while
all the chosen lines can simultaneously be defined locally after
conjugation. This separates the full field from every proper subfield.
A separate analysis at $2$ and $3$ gives the exact list of degrees.

Section~\ref{sec:criterion} establishes the boundedness criterion and
the result for curve targets. Sections~\ref{sec:curve}--\ref{sec:maps}
prove Theorem~\ref{t:arith}. Section~\ref{sec:logic} gives the two
nondefinability arguments. Section~\ref{sec:ind} describes the
independence of the resulting point conditions.

\section{Finite models and bounded degrees}\label{sec:criterion}

Products and finite disjoint unions realize intersections and unions
of point spectra. The finite type spectra form a bounded distributive
lattice $\mathcal L$ under inclusion, with the proper spectra as a
sublattice $\mathcal L_{\prm}$. An existential sentence gives a finite
type spectrum by disjunctive normal form, replacing $f\ne0$ by
$\exists t\ (ft=1)$. The converse follows from a finite affine cover.

A bounded distributive lattice is Heyting if for each $A,B$ there
is a greatest $D$ with $D\wedge A\le B$. Among all classes of fields
closed under extension the greatest solution for $\PP(X),\PP(Y)$
is precisely \eqref{e:R}. Indeed every solution containing $F$
contains all its extensions, and \eqref{e:R} itself is a solution.
The existence of a greatest solution in a smaller lattice requires
a separate argument.

\begin{proposition}\label{p:model}
For $X$ of finite type and $Y$ proper over $\QQ$, the class
$\ResImp(X,Y)$ is an increasing union of smooth projective spectra.
The following conditions are equivalent.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Membership in $\ResImp(X,Y)$ is first-order definable.
\item $\ResImp(X,Y)$ is a smooth projective spectrum.
\item There is a greatest $D\in\mathcal L$ with
$D\cap\PP(X)\subseteq\PP(Y)$.
\item There is a greatest such $D$ among members of $\mathcal L_{\prm}$.
\end{enumerate}
\end{proposition}

\begin{proof}
In (d) the condition on $D$ is tested by inclusion of classes,
even if $X$ is not proper. Let $F\in\ResImp(X,Y)$. Some finitely generated subfield $k/\QQ$
of $F$ belongs to this class. Indeed the field axioms, the
quantifier-free diagram of $F$ with constants for its elements,
and the assertions that $X$ has a point and $Y$ has none are
jointly inconsistent. By compactness only finitely many constants
from $F$ are needed. They generate a suitable $k$, since any extension
of $k$ satisfies the finite part of the diagram.

Choose a smooth projective integral model $B$ of $k$ by resolution
of singularities \cite{Hironaka}. Its generic point gives $B(F)\ne
\varnothing$. We claim $\PP(B)\subseteq\ResImp(X,Y)$. Suppose $L$
has points on both $B$ and $X$. At the chosen $L$-point of $B_L$
the completed local ring is $L[[t_1,\ldots,t_d]]$. Its fraction field
contains a copy of $k$. Indeed the component through this smooth
point dominates $B$ by flat base change, and completion is injective.
Thus the iterated Laurent series field $L((t_1))\cdots((t_d))$
contains both $L$ and a copy of $k$ over $\QQ$. It has an $X$-point,
hence a $Y$-point. Properness specializes the latter successively
to $L$. Applying this argument over each extension of a field with a
$B$-point proves the claim.

There are countably many such models up to isomorphism. Take
successive finite disjoint unions, allowing the empty scheme.
If (a) holds, compactness applied to the defining sentence and
the negations of these point conditions gives a finite subcover.
This proves (b). A greatest solution in either lattice must contain
every term of the union and is contained in the union by
\eqref{e:R}. It therefore equals $\ResImp(X,Y)$ and gives (a).
Finally (b) gives both (c) and (d).
\end{proof}

\begin{proposition}\label{p:bound}
Let $V$ be a smooth projective geometrically integral curve and $W$
a projective scheme, both over $\QQ$. Then
\begin{equation}\label{e:map}
 F\in\ResImp(V,W)\ \Longleftrightarrow\
 W(F(V))\ne\varnothing\ \Longleftrightarrow\
 \Hom_F(V_F,W_F)\ne\varnothing .
\end{equation}
For a fixed very ample line bundle $H$ on $W$, conditions
\textup{(a)--(d)} above are also equivalent to the following.
There is a bound $D$ such that, over every $F$ admitting a morphism,
one can choose $f:V_F\to W_F$ with $\deg f^*H\le D$.
\end{proposition}

\begin{proof}
The generic point gives the first implication. A rational map extends
at each closed point of the smooth curve by the valuative criterion.
Evaluating the morphism after arbitrary extension gives the converse.

Embed $W$ by $H$ in $\mathbb P^s$ and choose a positive-degree
divisor $A$ on $V$ over $\QQ$. For $k\ge 0$ consider tuples of $s+1$
sections of $\mathcal O_V(kA)$, not all zero, satisfying the homogeneous
equations of $W$ identically. These conditions are finite type over
$\QQ$ by writing the sections and their products in fixed bases.
Global sections commute with field extension. Such a tuple gives
a map with pullback degree at most $k\deg A$ after removing the
common zero divisor. Conversely, given $f$ of pullback degree $d$,
multiply the coordinate sections by a common nonzero section of
$\mathcal O(kA)\otimes(f^*H)^{-1}$. Riemann--Roch gives such a
section as soon as $k\deg A-d\ge g(V)$. Thus a uniform bound gives
a single finite type test. In the other direction all the tests
together cover \eqref{e:map}, so first-order definability gives
a finite subcover by compactness.
\end{proof}

Only one map of bounded degree is required over each field.
The geometric notion of $1$-boundedness in
\cite[Definition~1.10]{JK} bounds all maps from each fixed smooth
projective curve over an algebraically closed field.

\begin{theorem}\label{t:curves}
If $V,W$ are both smooth projective geometrically integral curves over
$\QQ$, the bound in Proposition~\ref{p:bound} exists.
\end{theorem}

\begin{proof}
It suffices to bound the degree of one map onto $W$ when a map exists
and $W(F)=\varnothing$. Write $g=g(V)$ and $h=g(W)$. Fix a divisor $A$
over $\QQ$ on $V$ of positive degree $e$. For $h\ge2$ the assertion
follows from Riemann--Hurwitz.

\emph{Genus zero.}
Given $f:V_F\to W_F$ of degree $d$, choose $k\in\ZZ$ with
$g\le d+ke\le g+e-1$. On $V_F\times W_F$ take the line bundle
\[
 (f\times\mathrm{id})^*\mathcal O_{W_F\times W_F}(\Delta)
                 \otimes\mathrm{pr}_1^*\mathcal O_{V_F}(kA),
\]
where $\Delta$ is the diagonal. Over an algebraic closure this is
the exterior product of a line bundle of degree $d+ke$ on $V$ and
$\mathcal O_{\mathbb P^1}(1)$. By Riemann--Roch and base change it has
a nonzero section over $F$, since $d+ke+1-g\ge1$. Its restriction
to the generic fibre over $V_F$ is nonzero by integrality. There
it cuts out a divisor of degree one, giving a point of $W(F(V))$.
In split coordinates the new map is given by the two coefficients
of this linear form, up to sign and order. After common zeros are
removed its degree is at most $g+e-1$. A constant map here would
contradict $W(F)=\varnothing$.

\emph{Genus one.}
If $g=0$ no nonconstant map is possible by Riemann--Hurwitz.
Otherwise let $B$ and $A_W$ be the Jacobians of $V$ and $W$.
A map $f$ induces a homomorphism $u:B_F\to (A_W)_F$
characterized by $u([x-y])=f(x)-f(y)$ on geometric points
\cite[Proposition~6.4]{MilneJ}. The group $\Hom_{\alg}(B,A_W)$ is free of finite
rank and unchanged by algebraically closed extension
\cite[Theorem~12.5 and Corollary~20.4(b)]{MilneA}. For invariance under extension
one descends a homomorphism to a finitely generated extension of
$\alg$, which is regular. A finite extension defines a basis, so the
Galois action factors through a finite group. As $F$ varies, after
choosing algebraic closures there are consequently just finitely
many possible fixed subgroups $M_F=\Hom_F(B_F,(A_W)_F)$.

For each such subgroup choose finitely many representatives modulo
$eM_F$. Write $u=u_0+ev$ with $u_0$ a representative. The map
$j_A:x\mapsto [ex-A]$ to $B$ is defined over $\QQ$. Using the action
of $A_W$ on $W$, replace $f$ by $x\mapsto f(x)-v(j_A(x))$.
Its induced homomorphism is $u_0$. This is nonzero since the new map
is defined over $F$ and $W(F)=\varnothing$. Geometrically two maps with the
same induced homomorphism differ by a translation, so have the same
degree. Explicitly, fix $x_0\in V(\alg)$. The representative $u_0$
gives the map $x\mapsto u_0([x-x_0])$ up to translation and
identification of $W$ with $A_W$ over $\alg$. Its degree is unchanged
under base extension. Only finitely many degrees can occur.
\end{proof}

A zero-dimensional smooth projective geometrically integral variety
over $\QQ$ is a point. Thus for a curve source the surface in
Theorem~\ref{t:main} has the least possible target dimension in
this smooth projective geometrically integral setting.

\section{A translation twist and a double cover}\label{sec:curve}

\subsection{The marked family}
On $U=\mathbb P^1_{\QQ}\setminus\{0,-1,-1/9,\infty\}$ use the family
\begin{equation}\label{e:E}
 E_u:\quad y^2+(1-u)xy-b_u y=x^3-b_u x^2,\qquad
 b_u=u+u^2,\qquad P_u=(0,0).
\end{equation}
This is the Tate normal form for $Y_1(6)$. In the form with independent
$b,u$, the points $2P_u,3P_u$ are $(b,bu),(u,b-u)$.
The latter is its own inverse precisely when $b=u+u^2$.
The discriminant is $u^6(u+1)^3(9u+1)$. The normal form is unique
for the marked isomorphism class \cite[\S2]{CCRS}. In particular a
marked pair and the pair with the negative marking have the same
parameter, by the isomorphism $[-1]$. The normal form is obtained over the field of the marked pair.
We use the analytic moduli description in \cite[Chs.~1--2]{DS}
for continuity of the marked parameter.

Put $T_u=3P_u$. Over $\QQ(i)$ compose ordinary conjugation $\sigma$
with translation by $T_u$. The resulting semilinear involution
$\gamma=t_{T_u}\circ\sigma$ exchanges the zero section and $T_u$.
The relatively ample divisor $[O]+[T_u]$ is $\gamma$-invariant,
so this descent datum is effective. Translation by $T_u$ commutes
with all translations. Hence the action of the original elliptic
family descends and the resulting smooth projective family
$\mathcal C\to U$ consists of torsors $C_u$ under $E_u$.

\subsection{Equations for the twist}
We give coordinates to check the descent and the places at infinity.
This is the usual type of quartic in descent by a two-isogeny
\cite[Proposition~X.4.9]{Sil}. Set
\[
 A=1+6u-3u^2,\qquad k=-u^3,\qquad
 t=x-u,\qquad v=y+\tfrac12((1-u)x-b_u).
\]
Then $v^2=t(t^2+At/4+k)$ and $T_u=(0,0)$ in these coordinates.
The chord through $T_u$ gives
\[
        (t,v)+T_u=(k/t,-kv/t^2).
\]
Thus $X=2iv/t$ and $Y_1=4i(t-k/t)$ are fixed by $\gamma$.
Since $X^2+A=-4(t+k/t)$ we obtain
\begin{equation}\label{e:quartic}
                   Y_1^2+(X^2+A)^2=64k .
\end{equation}
The inverse over $\QQ(i)$ is $t=-(X^2+A+iY_1)/8$ and
$v=-iXt/2$. Here $t$ cannot vanish on the affine quartic, since the
product of $X^2+A\pm iY_1$ is $64k\ne0$. The polynomial
$64k-(X^2+A)^2$ is squarefree, as
\begin{equation}\label{e:sep}
                    A^2-64k=(u+1)^3(9u+1)\ne0 .
\end{equation}
The smooth completion has two points at infinity. In coordinates
$h=1/X$, $l=Y_1/X^2$ its equation is
$l^2+(1+Ah^2)^2=64kh^4$, with $l=\pm i$ at $h=0$.
These charts describe the twist since the displayed birational maps
extend between smooth projective curves.

Set $u_0=-1/12$ and $(E,P,T,C)=(E_{u_0},P_{u_0},T_{u_0},C_{u_0})$.
With $Z=12X$, $W=144Y_1$, the curve $C$ has affine equation
\begin{equation}\label{e:source}
                       W^2+(Z^2+69)^2=768 .
\end{equation}
Direct substitution gives
\[
 c_4(E)=155/768,\qquad \Delta(E)=1331/20639121408,\qquad
 j(E)=2714704875/21296.
\]
Since a CM $j$-invariant is an algebraic integer,
$\operatorname{End}_{\alg}(E)=\ZZ$ \cite[Ch.~II]{SilAdv}.
We use the usual descriptions of isogenies, uniformization and
good reduction in \cite{Sil}.

\subsection{Two local conditions}
Put $z=12u+1$ and let $\nu:S\to\mathbb P^1_u$ be the smooth
projective double cover given by
\begin{equation}\label{e:S}
       w^2=B(u),\qquad B(u)=7(1-34z^2)(z^2+1)(z^2+4).
\end{equation}
The six roots are distinct, so $S$ has genus two. Write
$S^\circ=\nu^{-1}(U)$. Pull back $\mathcal C$ to $S^\circ$,
take a projective closure over $S$ and resolve away from this smooth
open family \cite{Hironaka}. This gives a smooth projective
geometrically integral surface $\pi:Y\to S$. Over $s\in S^\circ$
the fibre is the twist $C_{\nu(s)}$.

\begin{lemma}\label{l:local}
One has $S(\QQ_7)=\varnothing$ and $Y(\RR)=\varnothing$.
The real image of $S$ is the interval $I$ given by
$|12u+1|\le1/\sqrt{34}$, contained in $(-1/10,-1/20)$.
\end{lemma}
\begin{proof}
For primitive homogeneous coordinates $(Z:D)$ of $z$ over $\ZZ_7$,
each of $D^2-34Z^2$, $Z^2+D^2$, $Z^2+4D^2$ is a unit, since
$34,-1,-4$ are nonsquares modulo $7$. Including the factor $7$ gives
odd valuation even at infinity. This proves the first assertion.

The real image follows from the signs in \eqref{e:S} and the negative
leading coefficient. On $[-1/10,-1/20]$ we have $A>0$, $k>0$
and $A^2>64k$ by \eqref{e:sep}. This rules out real solutions of
\eqref{e:quartic}, and the points at infinity are not real either.
All real base points lie over $U$. Thus $Y(\RR)=\varnothing$.

We also record the position of $T_u$. The two roots of
$t^2+At/4+k$ are negative and distinct, so $t=0$ is the largest
root of the cubic. Hence $E_u(\RR)$ has two components and $T_u$
is on the identity component. In a real uniformization
$\CC/(\ZZ+i\tau_u\ZZ)$ with conjugation $z\mapsto\bar z$, it is
represented by $1/2$.
\end{proof}

\begin{lemma}\label{l:fibre}
For a formally real field $F$, every map $C_F\to Y_F$ is nonconstant
and has image a smooth fibre over $s\in S^\circ(F)$ algebraic over
$\QQ$. Its induced homomorphism $E_F\to E_{\nu(s),F}$ is an isogeny
of degree equal to the degree onto the image.
\end{lemma}
\begin{proof}
Apply the real closed field principle in a real closure of $F$
\cite{Marker}. We get $Y(F)=\varnothing$ and $S(F)=S^\circ(F)$.
The composition with $\pi$ is constant by Riemann--Hurwitz and its
value is $F$-rational since $H^0(C_F,\mathcal O)=F$. The same argument
excludes a constant map to $Y_F$. On the resulting fibre, choosing
geometric origins identifies the map with a translate of its induced
isogeny. The kernel is contained in $E[d]$ for some $d$.
In an algebraic closure of $F$ all of $E[d]$ is defined over
the algebraic closure of $\QQ$,
so the quotient has algebraic $j$-invariant. As $j(E_u)$ is a
nonconstant rational function of $u$ and $\nu$ is finite, $s$ is
algebraic as well.
\end{proof}

\subsection{A calculation at seven}
The reduction of \eqref{e:E} at $u_0$ is good at $7$. Its affine
points over $\FF_7$ are
\[
           (0,0),\ (0,6),\ (4,2),\ (6,0),\ (6,3).
\]
Consequently the Frobenius polynomial is
\begin{equation}\label{e:frob}
              X^2-2X+7=(X-1)^2+6.
\end{equation}

\begin{lemma}\label{l:small}
Every finite cyclic $\GalQ$-stable subgroup of $E(\alg)$ lies in
$\langle P\rangle$, where $\GalQ=\Gal(\alg/\QQ)$. Also
$E(\QQ)[6]=\langle P\rangle$.
\end{lemma}
\begin{proof}
For a prime $\ell\ge5$, a stable subgroup of order $\ell$ together
with $\langle P\rangle$ gives a rational cyclic isogeny of degree
$6\ell$. This is excluded by the Mazur--Kenku list
\cite[Theorem~5.1]{MJ}, consisting of $1$ through $19$ and
$21,25,27,37,43,67,163$. For $\ell=2,3$ the only eigenvalue
of Frobenius modulo $\ell$ is $1$. The eigenspace has dimension one
since $\ell^2$ does not divide $\#E(\FF_7)=6$. Thus the only possible
lines are the ones in $\langle P\rangle$. A stable cyclic subgroup
of order $4$ or $9$ would give a root of \eqref{e:frob} modulo $4$
or $9$ by applying Cayley--Hamilton to a generator. Neither root
exists. The assertion about rational six-torsion follows by reduction.
\end{proof}

\section{Fields of the cyclic kernels}\label{sec:fields}

Use $a,b,n,r_0$ as in Theorem~\ref{t:arith}. Work in a fixed
$\alg\subset\CC$ and write $G_K=\Gal(\alg/K)$ for number fields
inside it. We need independence at every prime used in
Theorem~\ref{t:arith}. We obtain it directly at the finite levels
required here. Serre's open image theorem will be used separately
in Lemma~\ref{l:finite} for kernels of arbitrary order.

\begin{lemma}\label{l:indep}
For any prime $r\equiv1\bmod24$, any $j\ge1$ and any $m\ge1$
prime to $r$, the action of $G_{\QQ(E[m])}$ on $E[r^j]$ contains
$\SL_2(\ZZ/r^j\ZZ)$.
\end{lemma}
\begin{proof}
Fix a place above $11$. At $11$ the equation for $E$ reduces to
$y^2+2xy=x^3$, with distinct rational tangent lines $y=0$ and $y=-2x$ at
the node. Its $c_4$ is a unit and $v_{11}(\Delta)=3$. Thus the
reduction is split multiplicative. Tate uniformization
\cite[Theorems~V.3.1 and V.5.3]{SilAdv} gives a parameter
$\lambda\in\QQ_{11}$ of valuation $3$ and an equivariant description
of $E[d]$ by $\mu_d$ and $\lambda^{1/d}$ modulo $\lambda^\ZZ$.

Write $m=11^e m_0$ with $11\nmid m_0$. Take a finite unramified
extension $U_{11}/\QQ_{11}$ containing $\mu_{m_0 r^j}$, and put
\[
       L=U_{11}(\mu_{11^e},\lambda^{1/m}).
\]
The degree over $U_{11}$ divides $\varphi(11^e)m$. Indeed, after
adjoining the roots of unity the remaining Galois group embeds in
$\mu_m$. As $r\ge73$, the ramification index over $\QQ_{11}$ is
prime to $r$, even when $11\mid m$. With normalized valuation,
$v_L(\lambda)=3e(L/\QQ_{11})$ is prime to $r$. Adjoining
$\lambda^{1/r^j}$ thus forces ramification index divisible by $r^j$,
so the degree is exactly $r^j$. All multipliers in $\mu_{r^j}$ occur
since $\mu_{r^j}\subset L$. Restricting the local action to algebraic
numbers gives the full upper unipotent group on $E[r^j]$ in the
Tate basis, acting trivially on $E[m]$.

By Lemma~\ref{l:small} some element of $\GalQ$ moves its fixed line
modulo $r$. Conjugating by this element preserves pointwise triviality
on $E[m]$. Primitive generators of the two fixed summands form a basis
modulo $r^j$, since they are independent modulo $r$. In this basis
we have both full elementary unipotent groups. They generate the
special linear group by elimination over the local ring
$\ZZ/r^j\ZZ$. Indeed one entry of a primitive column is a unit,
so row additions can make the top entry a unit, clear the bottom,
and take $(c,0)^t$ through $(c,1)^t$ and $(1,1)^t$ to $(1,0)^t$.
One more row addition clears the upper right entry.
\end{proof}

\subsection{Lines and their fields}
Choose a real uniformization $E(\CC)=\CC/(\ZZ+i\tau\ZZ)$ as in
Lemma~\ref{l:local}. Since $3P$ is in the identity component and the
component group has order two, so is $P$. We may take $P=1/6$.
For each prime $r\mid n$ choose the line
\[
 H_r=\begin{cases}
      \langle 1/r\rangle & r\mid a,\\
      \langle i\tau/r\rangle & r\mid b .
     \end{cases}
 \qquad H_n=\bigoplus_{r\mid n}H_r.
\]
Denote by $J_r$ the field fixed by the setwise stabilizer of $H_r$.
For a subset $D$ of the primes $\Sigma$ dividing $n$, write $J_D$
for the compositum of the $J_r$ with $r\in D$, and set
$J_\varnothing=\QQ$, $J=J_\Sigma$. Each chosen line is stable under
complex conjugation. Hence $J\subset\RR$. The embeddings of $J_D$
are indexed by all tuples of lines in the corresponding factors,
giving
\begin{equation}\label{e:J}
                       [J_D:\QQ]=\prod_{r\in D}(r+1).
\end{equation}
In fact Lemma~\ref{l:indep} with $m=n/r$ supplies each
$\SL_2(\FF_r)$ separately, and it acts transitively on the lines.
For the single-prime calculation with full general linear image see
\cite[Proposition~3.1 in the arXiv text]{Najman}.

\begin{lemma}\label{l:seven}
There is an embedding $J\hookrightarrow\QQ_7$. In particular
$S(J)=\varnothing$.
\end{lemma}
\begin{proof}
Fix a place above $7$. Each $E[r]$ for $r\mid n$ is unramified there.
Since $r\equiv1\bmod24$, quadratic reciprocity makes $-6$ a
square modulo $r$. Thus \eqref{e:frob} splits with distinct roots,
and one can choose a line fixed by the decomposition group in each
factor. A single conjugation sends all chosen $H_r$ to these lines by
the product action. The resulting conjugate of $J$ is fixed pointwise
by the decomposition group, giving the specified embedding.
Apply Lemma~\ref{l:local}.
\end{proof}

Let $\phi:E\to E'=E/H_n$ be the quotient over $J$. Mark it by
$P'=\phi(P)$, of order six, and let $u'\in U(J)$ be its parameter.

\begin{lemma}\label{l:sign}
One has $B(u')>0$ in the given embedding. For each $r\in\Sigma$
there is a real embedding of $J$ agreeing with the given one on
$J_{\Sigma\setminus\{r\}}$ and sending $B(u')$ to a negative number.
In particular
\begin{equation}\label{e:F}
                F_n=J(w'),\qquad w'=\sqrt{B(u')}\in\RR
\end{equation}
is quadratic over $J$. It is not obtained by composing $J$ with
a quadratic extension of any $J_D$ for $D\subsetneq\Sigma$.
\end{lemma}
\begin{proof}
The quotient lattice is $(1/a)\ZZ+(i\tau/b)\ZZ$. Scaling by $a$
gives period ratio $i\tau a/b$ and marking $a/6=1/6\bmod\ZZ$.
We bound the marked parameter on the entire path of ratios from
$1$ to $a/b$. For $t>0$ let $J_0(t)=j(it)$, where $j$ denotes the
modular invariant. Its Fourier product \cite[Lemma~20.3]{Suth}
with $q=e^{-2\pi t}$ is
\[
  J_0(t)=q^{-1}
  \frac{(1+240\sum_{m\ge1}\sigma_3(m)q^m)^3}
       {\prod_{m\ge1}(1-q^m)^{24}},
  \qquad \sigma_3(m)=\sum_{d\mid m}d^3.
\]
In particular $J_0(t)\ge e^{2\pi t}$ and
$e^{-2\pi t}J_0(t)$ decreases with $t$. By inversion
$J_0(t)=J_0(1/t)$. Since $127000<j(E)<128000<e^{4\pi}$ we have
$1/2<\tau<2$. For $9/10\le c\le10/9$ both
$|\tau c-\tau|$ and $|1/(\tau c)-1/\tau|$ are less than $2/9$.
Using the decreasing product on the increasing pair of arguments
and inversion for the reverse comparison gives
\[
     1/5 < e^{-4\pi/9}\le J_0(\tau c)/j(E)
                              \le e^{4\pi/9}<5 .
\]
Now write $j_u=c_4(u)^3/\Delta(u)$ for \eqref{e:E}, where
\[
        c_4(u)=9u^4+12u^3+30u^2+12u+1 .
\]
Substitution gives $j_{-7/72}<16000$ and $j_{-5/72}>850000$.
The continuous marked parameter for period ratio $i\tau c$
and marking $1/6$ starts at $u_0$ for $c=1$. It cannot cross
either endpoint by these bounds. Both endpoints lie in the
interior of $I$ since $12u+1=\pm1/6$ there. Hence $B(u')>0$.

Next replace just $H_r$ by the other conjugation-invariant line.
The new tuple gives a real embedding agreeing on all other factors.
The new period ratio is $i\tau a/(br^2)$ if $r\mid a$ and
$i\tau ar^2/b$ if $r\mid b$. After inversion in the first case
the imaginary part is at least $9r^2/20$. Thus the $j$-invariant
exceeds $10^{11}$, since $r\ge73$. On $I$ one has $|c_4|<3$
and $\Delta>20^{-6}(9/10)^3/10$, giving $|j_u|<10^{11}$.
This parameter lies outside $I$ and the sign is negative. Inversion
here is used only for $j$, without any change of the marking in
the parameter calculation. In particular $B(u')$ is not a square in $J$.

If $F_n=J(\sqrt d)$ with $d\in J_D^\times$, then $B(u')/d$
is a square in $J$. For $r\notin D$ the two real embeddings agree
on $d$ and give opposite signs on $B(u')$, a contradiction.
\end{proof}

\begin{example}\label{ex:pair}
For $a=p$ and $b=q$ we can see all four real embeddings of $J$.
Write $+$ for the real line and $-$ for the imaginary line. These
are the two eigenspaces of conjugation at each prime. The table
gives the quotient period ratio and the sign.
\begin{center}
\begin{tabular}{cccl}
\toprule
$p$-line & $q$-line & Period ratio & Sign of $B(u')$\\
\midrule
$+$ & $-$ & $i\tau p/q$ & positive\\
$-$ & $+$ & $i\tau q/p$ & positive\\
$+$ & $+$ & $i\tau pq$ & negative\\
$-$ & $-$ & $i\tau/(pq)$ & negative\\
\bottomrule
\end{tabular}
\end{center}
For the second row one rescales by $q$ instead of $p$.
Each positive embedding extends to two real embeddings of $F_n$,
so $F_n$ has exactly four real embeddings in this case.
\end{example}

\subsection{All intermediate fields}
The following argument uses the unipotent subgroups separately in
each factor. It also handles the possibility of an intermediate
field mixing several lines.

\begin{proposition}\label{p:fields}
The proper subfields of $F_n$ are
exactly the $J_D$ for $D\subseteq\Sigma$. In particular every
$s\in S(F_n)$ has field of definition $F_n$.
\end{proposition}
\begin{proof}
Write $F=F_n$ and suppose $\QQ\subseteq K\subseteq F$. Let
$D=\{r\in\Sigma:J_r\subseteq K\}$. In the product of the groups
$\GL_2(\FF_r)$ the image of $G_J$ contains the product of the
special linear stabilizers of the chosen lines by Lemma~\ref{l:indep}.
The image of $G_F$ has index at most two in that of $G_J$.
It therefore contains each upper unipotent group $U_r$ of odd
order $r$, supported on its single factor, in a basis adapted to $H_r$.

For $r\notin D$ some element of $G_K$ moves $H_r$. Conjugating
$U_r$ by this element supplies the unipotent group fixing a
different line, still supported on $r$ alone. In a basis of the
two lines these are the upper and lower elementary matrices. They
generate $\SL_2(\FF_r)$. Thus the orbit under $G_K$ of the tuple
defining $J$ has all possibilities outside $D$, independently,
and is fixed on $D$. Consequently
\[
        [KJ:K]=\prod_{r\notin D}(r+1)=[J:J_D],
        \qquad [K:J_D]=[KJ:J]\le2 .
\]
If the last degree is two and $D\ne\Sigma$, we obtain precisely
the compositum excluded by Lemma~\ref{l:sign}. If $D=\Sigma$ the
only quadratic enlargement is $F$ itself. This proves the field
list. Lemma~\ref{l:seven} excludes points of $S$ over each proper
subfield, since all are contained in $J$.
\end{proof}

\begin{corollary}\label{c:disjoint}
Let $\mathcal T$ be the field generated by the torsion of $E$ of
orders coprime to $n$. Then $F_n\cap\mathcal T=\QQ$. Also $F_n$
is linearly disjoint from every number field of degree less than
$r_0$.
\end{corollary}
\begin{proof}
Every subfield of $F_n$ other than $\QQ$ contains some $J_r$.
If $J_r\subseteq\mathcal T$, then $J_r\subseteq\QQ(E[m])$
for some $m$ prime to $n$ by finiteness. This contradicts
Lemma~\ref{l:indep}, since the special linear group moves $H_r$. For a number field of degree $d<r_0$, its normal
closure $N$ has degree dividing $d!$. If $J_r\subset N$, the image
of $G_N$ modulo $r$ would preserve $H_r$. But its index in
the image of $\GalQ$ divides $[N:\QQ]$ and the image is normal, so it
contains every element of order $r$. These include transvections
moving $H_r$ by Lemma~\ref{l:indep}. Thus $F_n\cap N=\QQ$, which suffices since $N$ is
Galois.
\end{proof}

\section{Classification of all maps over the chosen fields}\label{sec:maps}

Continue with $F=F_n$. Lemmas~\ref{l:fibre} and \ref{l:seven} and
Proposition~\ref{p:fields} show that no proper subfield of $F$ admits
a map from $C$ to $Y$. To classify the maps over $F$ we first show
that every prime of $n$ must appear in the primitive kernel.

\begin{lemma}\label{l:kernel}
Suppose $s=(u,w)\in S^\circ(F)$ and $E_u$ is geometrically isogenous
to $E$. A generator of $\Hom_{\alg}(E,E_u)$ has cyclic kernel of
the form
\[
                         H_n\oplus H_0,\qquad H_0\subseteq\langle P\rangle .
\]
\end{lemma}
\begin{proof}
The group of homomorphisms has rank one because $\operatorname{End}_{\alg}E
=\ZZ$ and an isogeny becomes invertible after tensoring with $\QQ$.
Its generator $\psi$ has cyclic kernel $H$, since a noncyclic kernel
would contain $E[\ell]$ for some prime $\ell$ and make $\psi$ divisible
by $\ell$. Conjugation by $G_F$ acts on the generator by signs, so
$H$ is stable. Its part of order coprime to $n$ is stable under
$\GalQ$ by Corollary~\ref{c:disjoint} and the Galois property of
$\mathcal T/\QQ$. Apply Lemma~\ref{l:small} to obtain $H_0$.

At $r\mid n$ the only possible order-$r$ subgroup is $H_r$, by the
unipotent group in the proof of Proposition~\ref{p:fields}. Moreover
on $E[r^2]$ the image of $G_J$ contains the kernel of
reduction in $\SL_2(\ZZ/r^2\ZZ)$, by Lemma~\ref{l:indep}
with $m=n/r$. This $r$-group survives passage to $G_F$ because
$r$ is odd. It stabilizes no cyclic group of order $r^2$.
Indeed, complete a generator to a basis and add $r$ times the second
basis vector to the first. This also excludes larger cyclic $r$-groups
by taking their characteristic subgroup of order $r^2$.

Consequently $H=H_0\oplus\bigoplus_{r\in D} H_r$ for some
$D\subseteq\Sigma$. This subgroup is defined over $J_D$, so
$j(E_u)=j(E/H)\in J_D$. The rational function $j_u$ has degree
at most $12$ by the displayed formulas for $c_4$ and $\Delta$.
Since $\QQ(u,w)=F$ by Proposition~\ref{p:fields}, this gives
\[
              [F:J_D]\le [F:\QQ(j(E_u))]\le 2\cdot12 .
\]
If a prime is missing from $D$, then
$[F:J_D]\ge 2(r_0+1)>24$ by \eqref{e:J} and \eqref{e:F}.
Thus $D=\Sigma$.
\end{proof}

\begin{proposition}\label{p:maps}
Put $s_\pm=(u',\pm w')$. The quotient $\phi$ descends to maps
$f_\pm:C_F\to Y_{s_\pm}$. All morphisms from $C_F$ to $Y_F$
are obtained, with the fibre inclusion understood, as
\begin{equation}\label{e:all}
            t_Q\circ f_\pm\circ[m]_C,\qquad
            Q\in E_{u'}(F),\quad m\in\ZZ\text{ odd}.
\end{equation}
Here $t_Q$ is translation and $[m]_C$ is multiplication in the
chosen split presentation of the twist.
\end{proposition}
\begin{proof}
Identify $(E',P')$ with $(E_{u'},P_{u'})$ over $J$. The quotient
carries $T$ to $T_{u'}$, so it intertwines the translation descent
data. The same holds for multiplication by any odd integer on $E$,
as $[m]T=T$. This constructs \eqref{e:all}, each map of degree $nm^2$
onto its image.

Conversely, by Lemma~\ref{l:fibre} a map has image a fibre at
$s=(u,w)$ and induces a homomorphism $m\psi$ with $m\ne0$ and
$\psi$ a geometric generator. The homomorphism $\psi$ itself is
defined over $F$, by torsion-freeness of the Hom group.
In the split presentation over $F(i)$ write the map $x\mapsto
m\psi(x)+Q_0$. For $\sigma$ the nontrivial element of
$\Gal(F(i)/F)$, descent says
\begin{equation}\label{e:descent}
                m\psi(T)+Q_0=\sigma Q_0+T_u.
\end{equation}
If $m\psi(T)=0$ then $Q_0$ represents an $F$-point on the target
twist, contrary to Lemma~\ref{l:fibre} and its proof. Thus $m$ is
odd and the subgroup $H_0$ of Lemma~\ref{l:kernel} has odd order.

If $|H_0|=3$, then $H_0=\langle 2P\rangle$ and the image of
$E[3]$ under $\psi$ is a line with the mod-$3$ cyclotomic character.
Indeed the kernel on $E[3]$ is the line spanned by $2P$, fixed pointwise, and the
determinant on $E[3]$ is cyclotomic by the Weil pairing.
Since $F$ has a real embedding the character is nontrivial. Thus
the image line differs from $\langle 2P_u\rangle$. Now
$\psi(E[9])$ contains $E_u[3]$, because the composition with the
dual isogeny is multiplication by $3n$ and $[3n]E_u[9]=E_u[3]$.
The restriction of $\psi$ to $E[9]$ has kernel of order three.
The preimage of $\langle 2P_u\rangle$ inside $E[9]$ therefore has
order nine and differs from $E[3]$, the only noncyclic subgroup of
order nine. It is a cyclic $G_F$-stable subgroup of order nine. As $3\nmid n$,
Corollary~\ref{c:disjoint} makes it $\GalQ$-stable, contradicting
Lemma~\ref{l:small}.

We conclude that $\ker\psi=H_n$. The induced isomorphism $E'\to E_u$
is defined over $F$. Pulling $P_u$ back to $E'$ and then through the
isomorphism $E[6]\to E'[6]$ gives an $F$-rational point of order six.
Corollary~\ref{c:disjoint} and Lemma~\ref{l:small} give
$E(F)[6]=\langle P\rangle$, so this point is $\pm P$. It follows
that $u=u'$ and $s=s_\pm$. The homomorphism $\phi$ has cyclic kernel,
hence is primitive. Absorbing a sign into $m$ identifies the linear
part with that of $f_\pm\circ[m]_C$. The difference of the two
maps is a constant point in $E_{u'}(F)$ by descent.
\end{proof}

Equations~\eqref{e:J} and \eqref{e:F}, Proposition~\ref{p:fields},
Corollary~\ref{c:disjoint} and Proposition~\ref{p:maps} prove
Theorem~\ref{t:arith}. In particular, for any ample $H$ on $Y$,
$\deg f^*H\ge n$ over $F_n$, since the degree of $H$ on the image
fibre is a positive integer.

\section{Two different definability questions}\label{sec:logic}

\subsection{All fields}
Take successive pairs of consecutive primes $1\bmod24$ as
described after Theorem~\ref{t:arith}, discarding an initial segment
so that the ratio bound holds throughout. Write $F_i$ for the fields and $\mathcal U$
for a nonprincipal ultrafilter on the index set $\mathbb N$. Define
\[
                             F_*=\prod_{\mathcal U}F_i .
\]
Every $F_i$ belongs to $R$ by \eqref{e:map}. By {\L}o\'s's theorem
\cite{Marker}, $F_*$ is formally real, since for each fixed $k$
the sentence excluding $-1$ as a sum of $k$ squares holds in every
factor. Moreover $\QQ$ is relatively algebraically closed in $F_*$.
Each irreducible polynomial over $\QQ$ of degree greater than one
eventually has no root in $F_i$ by Corollary~\ref{c:disjoint}, so has
none in $F_*$.

If $F_*\in R$, Lemma~\ref{l:fibre} would supply an algebraic $S$-point
over $F_*$. This would lie in $S(\QQ)$, contradicting
Lemma~\ref{l:local}. Alternatively, a map over $F_*$ would satisfy
one of the fixed finite type tests of Proposition~\ref{p:bound}.
It would give maps of bounded pullback degree in almost all the
factors, contrary to Theorem~\ref{t:arith}.

Every class axiomatizable by a set of sentences is closed under
ultraproducts. This proves the negative assertion of
Theorem~\ref{t:main}(i). Proposition~\ref{p:model} gives its
increasing union assertion and part (iii), so neither
$\mathcal L$ nor $\mathcal L_{\prm}$ is Heyting.

\begin{corollary}\label{c:ultra}
The natural embedding
\[
                F_*(C)\ \lhook\joinrel\longrightarrow\
                        \prod_{\mathcal U}F_i(C)
\]
is not existential. A single existential sentence with rational
constants holds on the right and fails on the left.
\end{corollary}
\begin{proof}
The map on $F_*\otimes_{\QQ}\QQ(C)$ is injective. In a finite sum,
take the functions in $\QQ(C)$ linearly independent over $\QQ$.
They remain independent over each $F_i$ by geometric integrality,
so a zero image forces every coefficient to vanish in $F_*$.
Pass to fractions. The sentence asserting the existence of a
$Y$-point distinguishes the two fields by {\L}o\'s's theorem and
\eqref{e:map}.
\end{proof}

\subsection{Number fields}
Over number fields the full first-order language can express the
existence of a map of some unspecified degree. We first isolate the
obstruction to doing this existentially.

\begin{lemma}\label{l:finite}
For every integer $d\ge1$ there are only finitely many
$s\in S^\circ(\alg)$ of degree at most $d$ for which
$E_{\nu(s)}$ is geometrically isogenous to $E$.
\end{lemma}
\begin{proof}
By Serre's open image theorem \cite{Serre}, the image of
$\GalQ$ on the full Tate module of $E$ has finite index $I_E$
in $\GL_2(\widehat{\ZZ})$. For the present parameter $s$ choose a
generator of the geometric Hom group. Its cyclic kernel is stable
under $G_{\QQ(s)}$ by the sign action on a rank-one group, as at
the start of Lemma~\ref{l:kernel}. If its
order is $m$, its orbit under $\GL_2(\widehat{\ZZ})$ has size
\[
                        m\prod_{\ell\mid m}(1+1/\ell).
\]
Indeed this group acts transitively on cyclic subgroups of order
$m$. For $\ell^j$ count primitive vectors modulo $\ell^j$ and
divide by the number of generators. The orbit under $\GalQ$ has
size at least $m/I_E$ and at most $d$, so $m\le I_Ed$. Only finitely
many kernels occur. Each resulting $j$-invariant has finite preimage
on $S^\circ$.
\end{proof}

\begin{proposition}\label{p:nf}
On number fields admitting a real embedding
there is no existential or universal definition of $R$.
More precisely, if an existential sentence implies membership in
$R$ on this class, it holds in at most finitely many of the $F_i$.
\end{proposition}
\begin{proof}
The universal case follows by passing from any $F_i$ to $\QQ$,
which is outside $R$ by Lemmas~\ref{l:local} and \ref{l:fibre}.
Suppose an existential sentence is sufficient for membership and
holds in infinitely many $F_i$. Let $Z$ be its finite type
model and stratify $Z_{\rm red}$ into finitely many smooth
integral locally closed pieces. Some piece $V$ has points over
infinitely many $F_i$. In particular $V(\RR)\ne\varnothing$.
The algebraic closure of $\QQ$ in $\QQ(V)$ is a number field.
Its elements are regular on $V$ by normality, so it embeds into
every one of these $F_i$. By Corollary~\ref{c:disjoint} it equals
$\QQ$. Thus $V$ is geometrically integral. If $\dim V=0$ this
already gives a $\QQ$-point, a contradiction.

Let $d_V=\dim V>0$. Choose a separating transcendence basis and
shrink to a nonempty open of $V$ finite \etale\ of degree $D$ over
an open of $\mathbb A^{d_V}_{\QQ}$. The image on real points contains
a nonempty Euclidean open set, since smooth real points are Zariski
dense here and the map is locally a real diffeomorphism.
Let $L/\QQ$ be finite Galois containing all the coordinates of the
parameters of Lemma~\ref{l:finite} of degree at most $D$.

For a related use of Hilbert irreducibility to control algebraic
constants in existential definitions, compare
\cite[proof of Proposition~5.5]{EMSW}.
The composite cover obtained by extending constants to $L$ and
mapping back to the same rational affine open is integral
as a $\QQ$-scheme by geometric integrality of $V$ and has degree $D[L:\QQ]$. Hilbert
irreducibility with real approximation supplies a rational point
in the indicated Euclidean open where the composite fibre is
integral \cite[Proposition~3.3.5 and Theorem~3.5.3]{SerreTopics}.
Indeed one uses a primitive element of $L(V)/\QQ(\mathbf t)$, where
$\mathbf t$ denotes the coordinates of the affine space. Irreducibility
over $\QQ(\mathbf t)$ suffices, even though the composite cover
has enlarged constants. After further shrinking, powers of the primitive element
give a basis for the finite algebra over the affine open.
The irreducibility of its specialized polynomial therefore makes
the whole fibre integral. One avoids the exceptional thin set by
imposing local conditions away from the real place and applying
weak approximation. Only the original cover needs a real point.
The original fibre then has algebra a number field $K$ of degree
$D$ with a real embedding, and $K\otimes_{\QQ}L$ is a field.
Thus $K$ is linearly disjoint from $L$.

Now $V(K)\ne\varnothing$ implies $K\in R$ by sufficiency.
Lemma~\ref{l:fibre} would give an isogenous parameter over $K$.
Its degree is at most $D$, so its coordinates lie in $K\cap L=\QQ$,
again impossible.
\end{proof}

\begin{proof}[Proof of the positive assertion of Theorem~\ref{t:main}(ii)]
Rumely \cite[Theorem~3 and \S5, Lemma~7]{Rumely} uniformly defines the natural
numbers and codes arbitrary finite sequences of field elements over
number fields. Thus one can interpret $F[t]$ using coefficient lists
modulo trailing zeros. Codes are tuples quantified in the field,
with no parameters depending on $F$. Addition is coefficientwise, and convolution
is definable by coding the lists of partial sums. Pairs of polynomials
with nonzero denominator then interpret $F(t)$. Choose a transcendental
$t\in\QQ(C)$ and a primitive element for $\QQ(C)/\QQ(t)$.
Its fixed minimal polynomial stays irreducible over $F(t)$ by
geometric integrality. Arithmetic in the corresponding power basis
interprets $F(C)$ uniformly, so the $Y$-point sentence translates
into one first-order sentence over $F$. This proves the positive
assertion. Proposition~\ref{p:nf} and Theorem~\ref{t:curves} complete
the proof of Theorem~\ref{t:main}.
\end{proof}

\subsection{One equation over a rational function field}\label{sec:poly}

The negative results can be checked without naming coordinates on a
projective model of $Y$. In this subsection $Z$ is a named
indeterminate. With $A=1+6u-3u^2$ and $B(u)$ as in
\eqref{e:S}, put
\begin{align*}
 d &= 768-(Z^2+69)^2, & L &=x_0^2+d x_1^2+A,\\
 R_0 &=y_0^2+d y_1^2+L^2+4d x_0^2x_1^2+64u^3,
 & R_1 &=2y_0y_1+4Lx_0x_1 .
\end{align*}

\begin{corollary}\label{c:equation}
For every formally real $F$, membership in $R$ is equivalent to
solvability over $F(Z)$ of the single equation
\begin{equation}\label{e:single}
        (w^2-B(u))^2+R_0^2+R_1^2=0
\end{equation}
in $u,w,x_0,x_1,y_0,y_1$. The polynomial belongs to
$\ZZ[Z][u,w,x_0,x_1,y_0,y_1]$ and has total degree twelve in the
six unknowns. Thus this solvability condition has no first-order
definition on the class of formally real ground fields and no
existential definition even on number fields with a real embedding.
\end{corollary}
\begin{proof}
Since $d$ is squarefree of degree four, \eqref{e:source} gives
$F(C)=F(Z)[W]/(W^2-d)$ with basis $1,W$. Riemann--Hurwitz
and properness give
\[
                    S(F(C))=S(F(Z))=S(F).
\]
Indeed any point on the left or in the middle defines a map from
$C_F$ or $\mathbb P^1_F$ to $S_F$, necessarily constant. All these
points lie over $U$ by Lemma~\ref{l:local} and the real closed field
principle. Also $i\notin F(C)$ by geometric integrality of $C$,
so neither point at infinity of \eqref{e:quartic} is available.

A point of $Y(F(C))$ is thus given by $(u,w)\in S^\circ(F)$ and
an affine fibre point with $X=x_0+x_1W$, $Y_1=y_0+y_1W$.
Reducing the equation of the fibre modulo $W^2-d$ gives
$R_0+R_1W=0$. Conversely the three equations
$w^2=B(u)$, $R_0=R_1=0$ over $F(Z)$ give such a point,
since the first forces $(u,w)\in S(F)$.
They combine into \eqref{e:single} because $F(Z)$ is formally real.
In fact $F(C)$ admits no ordering by \eqref{e:source}. The
sum-of-squares step takes place entirely in $F(Z)$.
Now apply \eqref{e:map} and Theorem~\ref{t:main}.
\end{proof}

The named indeterminate matters. For equations with coefficients
in $F$ alone, a solution in $F(Z)$ specializes to one in the infinite
field $F$ by avoiding finitely many poles.

\section{Independent point conditions inside the implication}\label{sec:ind}

Let $\mathcal A$ consist of arbitrary unions of point spectra of
smooth projective schemes over $\QQ$, ordered by inclusion. It is
closed under finite intersections by products. Write
$B_i=\PP(\Spec F_i)$. A field belongs to $B_i$ exactly when it
contains a copy of $F_i$.

\begin{proposition}\label{p:private}
If $W$ is smooth projective integral over $\QQ$,
$\PP(W)\subseteq R$ and $W(F_i)\ne\varnothing$, then
$\PP(W)=B_i$. Hence each $B_i$ must occur in every representation
of $R$ as a union of smooth projective integral spectra.
\end{proposition}
\begin{proof}
The field $k=\QQ(W)$ is formally real. Indeed at the smooth
$F_i$-point the completion argument of Proposition~\ref{p:model}
embeds $k$ into an iterated Laurent series field over $F_i$,
which is orderable. Write $L$ for the algebraic closure of $\QQ$
in $k$. It embeds into $F_i$ by normality of $W$. Since $k\in R$,
Lemma~\ref{l:fibre} gives a point of $S$ over $L$. Its image in
$S(F_i)$ generates $F_i$ by Proposition~\ref{p:fields}. Thus the
embedding of $L$ is onto. Every $W$-point over a field supplies
a copy of $L$ by evaluation of regular constants. Conversely a
copy of $F_i$ supplies a $W$-point by base change. For the last
claim apply this equality to any member of the union covering $F_i$.
\end{proof}

\begin{corollary}\label{c:ind}
Pass to a subsequence and reindex it by $\mathbb N$. For each finite
$I\subset\mathbb N$ the smallest degree of a number field in every
$B_i$ with $i\in I$ equals
\[
                          \prod_{i\in I}[F_i:\QQ].
\]
The corresponding compositum belongs to none of the other selected
$B_j$. There is an interval in $\mathcal A$ with upper endpoint $R$
order-isomorphic to the power set of $\mathbb N$.
\end{corollary}
\begin{proof}
Inductively take $r_0$ larger than the degree of the common normal
closure of all earlier selected fields. By Corollary~\ref{c:disjoint}
each new field, and each of its conjugates, is linearly disjoint from
that normal closure. Hence any choice of one conjugate per selected
index has compositum of the product degree, by increasing order.
This proves the minimum. If the compositum already contained a
copy of another selected field, adjoining that copy would leave its
degree unchanged, contrary to the product formula for the enlarged
index set.

Let $R_0$ be the union of all smooth projective integral spectra
contained in $R$ that miss every selected $F_i$. Any smooth projective
scheme is a finite disjoint union of smooth projective integral
schemes, allowing the empty union. By Proposition~\ref{p:private}
every member of the interval $[R_0,R]$ has the form
\[
                      R_0\ \cup\ \bigcup_{i\in A}B_i,
                      \qquad A\subseteq\mathbb N .
\]
All these unions belong to the interval. Testing on the selected
$F_i$ recovers inclusion of the subsets, as required.
\end{proof}

\section*{AI use declaration}
OpenAI's ChatGPT assisted with mathematical derivations, literature
searches, finite calculations and preparation of the text.

\needspace{12\baselineskip}

\end{document}